\documentclass[11pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=-1\fi
\usepackage[letterpaper,margin=0.85in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\usepackage{txfonts}
\usepackage{microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Prescribing the corners of asymptotic R\'enyi entropy for group walks},pdfauthor={Mark Gladden - Astra 6.3}}
\definecolor{ink}{HTML}{1E4968}
\definecolor{aqua}{HTML}{007568}
\definecolor{rust}{HTML}{A24414}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}{Lemma}
\newtheorem{proposition}[lemma]{Proposition}

\theoremstyle{definition}

\DeclareMathOperator{\supp}{supp}
\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dd}{\mathrm d}
\newcommand{\Z}{\mathbb Z}
\newcommand{\unit}{\mathbf{1}}
\newcommand{\jump}{\Delta}
\title{Prescribing the corners of asymptotic R\'enyi entropy\\for group walks}
\author{Mark Gladden - Astra 6.3\\\small\href{https://eqp.ai}{EQP.ai} research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Golubeva, Pan and Tamuz asked whether the asymptotic R\'enyi entropy of a finitely supported group walk is always differentiable in its order above one. We realize every finite subset of $(1,\infty)$ as its exact set of nondifferentiability. For symmetric walks the possible finite sets are precisely the finite subsets of $(1,2)$. The laws can be aperiodic and generate the group as a semigroup. For one prescribed order we use a free product of two lattices. At the critical order, the sum of powers of the single-factor first-hit generating functions equals one at time parameter one. With a positive time-change derivative and summability at a smaller order, a corner occurs exactly when this sum has a finite left derivative in that parameter. For simple walk on $\Z^d*\Z^d$, the linear part of the pressure begins with matching slopes in dimension six and with a corner in every dimension at least $23$.
\end{abstract}

\section{Where can differentiability fail?}\label{sec:main}

Let $\mu$ be a finitely supported probability measure on a group $\Gamma$. Write $p_n=\mu^{*n}$ for the law of the product of $n$ independent steps, with $p_0=\delta_e$ at the identity $e$. For real $q>1$ define the pressure and the asymptotic R\'enyi entropy by
\begin{equation}\label{eq:def}
 P_\mu(q)=\lim_{n\to\infty}\frac1n\log\sum_{x\in\Gamma}p_n(x)^q,
 \qquad h_q(\mu)=\frac{P_\mu(q)}{1-q}.
\end{equation}
All logarithms are natural. We often omit $\mu$ and write $P(1)=0$. A \emph{corner} is a point at which both one-sided derivatives exist, are finite and differ.

Golubeva, Pan and Tamuz \cite[Theorem~1 and the paragraph following it]{GPT} proved continuity on $(1,\infty)$ and asked whether differentiability always holds there. Their simple walk on a free group loses a second derivative at two but has a first derivative there \cite[Theorem~3 and p.~14]{GPT}. We show that even the first derivative can fail, at orders one can specify in advance.

\begin{theorem}[Finite corner sets]\label{th:finite}
As $\Gamma$ and the finitely supported laws $\mu$ generating $\Gamma$ as a semigroup vary, every finite subset of $(1,\infty)$ occurs as the exact set of orders in that interval where $q\mapsto h_q(\mu)$ is not differentiable. For symmetric laws the possible finite sets are exactly the finite subsets of $(1,2)$. In each case all failures are corners and the realizing laws can be aperiodic. For a singleton, one may take $\Gamma=\Z^d*\Z^d$ for some $d$.
\end{theorem}

Symmetry means $\mu(x)=\mu(x^{-1})$. Both the dimension and the real step probabilities may depend on the prescribed order. Whether a single finitely supported law can have infinitely many corners remains open here. The question of Fellin, Kl\"otzer and Sava-Huss \cite[\S6]{FKS} about $t\mapsto t h_{1-t}$ for $0<t<1$ concerns orders below one.

\subsection{Two ways to reach a linear branch}

The main construction takes each step in one of two lattice factors, chosen with equal probabilities. Let $H(x)$ be the probability of ever hitting $x$ from $0$ for the walk confined to one factor. We choose its law so that at the desired order $\alpha$,
\[
                         \sum_{x\ne0} H(x)^\alpha=1.
\]
Every path to a reduced word visits its successive syllable prefixes. This makes the sum above a geometric ratio. As $q$ increases to $\alpha$, the radius of spatial summability of the Green function increases to $z(1)$, defined in \eqref{eq:clock}. This radius is a supremum. At $\alpha$ the series diverges at $z(1)$. Above $\alpha$ it converges there with the same radius and hence linear pressure. The rate at which the radius reaches its limit decides whether there is a corner.

\begin{theorem}[Simple walk on two lattices]\label{th:uniform}
Give each signed coordinate step in either factor of $\Z^d*\Z^d$ probability $1/(4d)$, with $d\ge6$. For the simple walk on one lattice there is a unique
$\alpha_d\in(d/(d-2),2)$ with $\sum_{x\ne0}H(x)^{\alpha_d}=1$.
Writing $\rho$ for the $\ell^2$ operator norm of the free-product walk, we have
\[
 P(q)>q\log\rho\quad(1<q<\alpha_d),\qquad
 P(q)=q\log\rho\quad(q\ge\alpha_d).
\]
The only possible corner is at $\alpha_d$. It occurs if and only if
\begin{equation}\label{eq:test}
                   (d-2)(\alpha_d-1)>4.
\end{equation}
There is no corner for $d=6$, and there is one for every $d\ge23$.
\end{theorem}

We make no claim of sharpness for the bound $23$. We leave the evaluation of the criterion in dimensions $7$ through $22$ open. In particular, locating the start of the linear branch and detecting a corner there are separate questions.

\subsection{Relation to earlier work}

For random walks on free products we use the classical change of variable between the whole walk and a factor, and the multiplication of first-hit generating functions at compulsory visits. See Candellero and Gilch \cite[(2.4)--(2.9)]{CG} and Candellero, Gilch and M\"uller \cite[(2.3)--(2.11), (4.1)]{CGM}. The latter authors sum first-hit weights with a word-length variable. Taking powers preserves the multiplication rule. We use those powers with no length weight and vary the time parameter to recover \eqref{eq:def}. He \cite[Lemmas~2--3]{He} uses an excursion decomposition and a derivative estimate for a scalar spectral edge. For entropy we need the derivative of a spatial sum, which can be infinite even when the scalar return derivative is finite.

Return asymptotics as the law varies have long been studied for these lattice products. We use the model and identities of \cite{CG} independently of the classification proposed there. Dussaule, Peign\'e and Tapie \cite[Theorems~1.1--1.2 and \S3.1]{DPT} identified a problem with \cite[Lemma~4.5]{CG} and found additional return regimes for products with unequal ranks. Our estimates below are direct.

Dussaule, Wang and Yang \cite[Theorem~7.9 and Lemma~7.16]{DWY} study Green Poincar\'e series and the growth of sums of powers on word spheres. For pairs with rapid decay, Yao \cite[Theorem~2.18 and Proposition~2.24]{Yao} gives an operator spectral-radius formula and continuity for $1<q\le2$. Our spatial summability argument requires no rapid decay hypothesis. In symbolic dynamics, Kucherenko and Quas \cite[Corollary~18 and the end of \S6]{KQ} prescribe even countable sets of first-order transitions using continuous potentials on full shifts. Here the pressure must come from independent letters whose probabilities are summed over all words with the same group endpoint.

\section{Pressure, spatial summability and the symmetric endpoint}\label{sec:pressure}

We recall two elementary facts behind \eqref{eq:def}, cf.\ \cite[\S2]{GPT}. Grouping products $p_n(x)p_k(y)$ according to $xy$ increases the sum of their $q$th powers for $q>1$. Thus the power sums are supermultiplicative. They lie between $|\supp\mu|^{n(1-q)}$ and $1$, so the limit exists and is finite. Convexity of the log power sums passes to $P$. Its one-sided derivatives are finite inside $(1,\infty)$, and at each $\alpha>1$ the jump from the left derivative to the right derivative satisfies
\begin{equation}\label{eq:jump}
 \jump h'(\alpha)=\frac{\jump P'(\alpha)}{1-\alpha},\qquad
 \jump P'(\alpha)=P'(\alpha+)-P'(\alpha-)\ge0 .
\end{equation}
In particular, every failure of differentiability is a downward jump of the entropy slope.

For $z\ge0$ let $G_z(x)=\sum_{n\ge0}z^n p_n(x)$, allowing infinite values. Then
\begin{equation}\label{eq:radius}
 \exp(-P(q)/q)=\sup\{z\ge0:G_z\in\ell^q(\Gamma)\}.
\end{equation}
Indeed $\norm{p_n}_q^{1/n}\to e^{P(q)/q}$. Below the indicated radius $\sum_n z^n\norm{p_n}_q$ converges. Above it even the norms of the individual terms are unbounded and each term is bounded pointwise by $G_z$. The value of the sum at equality can be left undecided.

\begin{proposition}[Symmetric endpoint]\label{prop:symm}
For a symmetric law let $A$ be convolution on $\ell^2$, $\rho=\norm{A}$, $B_k$ the ball of radius $k$ in the support, and $v=\lim_k k^{-1}\log|B_k|$. Then
\begin{align}
 0\le P(q)-q\log\rho
 &\le q\log\cosh\big((1/q-1/2)v\big) &&(1\le q\le2),\label{eq:carne}\\
 P(q)&=q\log\rho &&(q\ge2).\label{eq:linear}
\end{align}
The upper bound in \eqref{eq:carne} is attained by simple walk on each free group of rank at least two. In particular $P'(2)=h'(2)=\log\rho$ for every symmetric law.
\end{proposition}

\begin{proof}
Work on the generated subgroup. Submultiplicativity gives the volume limit. By the spectral theorem $\norm{p_n}_2^{1/n}\to\rho>0$. Indeed, $\norm{p_n}_2^2$ is the $2n$th spectral moment of $A$ at $\delta_e$, and any spectral projection annihilating $\delta_e$ annihilates its translates on the opposite side and hence vanishes. For $q\le2$ we have $\norm{p_n}_q\ge\norm{p_n}_2$. For $q\ge2$ the reverse inequality and $p_{2n}(e)=\norm{p_n}_2^2$ give \eqref{eq:linear}, recovering \cite[Theorem~1(3)]{GPT} including the endpoint.

We use Carne's transmutation formula \cite[Theorem~2]{Carne}, as reproduced by Gou\"ezel, Math\'eus and Maucourant \cite[Lemma~4.2 and (4.1)]{GMM}. For the sum $W_n$ of $n$ independent uniform signs and the Chebyshev polynomials $T_k(\cos\theta)=\cos(k\theta)$,
\[
 p_n=\rho^n\E\big[T_{|W_n|}(A/\rho)\delta_e\big].
\]
This follows from $\E\cos(W_n\theta)=\cos^n\theta$. The vector $T_k(A/\rho)\delta_e$ has norm at most one in $\ell^2$ and support in $B_k$. With $b=1/q-1/2\ge0$ and $|B_k|\le C_\varepsilon e^{(v+\varepsilon)k}$, H\"older's inequality on the support and the triangle inequality give
\[
 \norm{p_n}_q\le\rho^n C_\varepsilon^b \E e^{b(v+\varepsilon)|W_n|}
 \le 2\rho^n C_\varepsilon^b\cosh\big(b(v+\varepsilon)\big)^n .
\]
Take exponential rates and let $\varepsilon\downarrow0$. The right side of \eqref{eq:carne} vanishes quadratically at two, giving the derivative of $P$ there and, by \eqref{eq:def}, that of $h$.

For simple walk in rank $D\ge2$, set $v=\log(2D-1)$ and let $\mathcal H$ be binary entropy. The free-group formula \cite[(3.3) and its proof]{GPT} gives for $1<q<2$
\[
 \frac{P(q)}q=-\log(2D)+(1-1/q)v+
 \max_{1/2\le p\le1}\{\mathcal H(p)+2bvp\}.
\]
The maximum is $\log(1+e^{2bv})$. This gives $\log(2e^{v/2}/(2D))+\log\cosh(bv)$, with the first term equal to $\log\rho$ by continuity at two. The identity at one follows by substitution.
\end{proof}

\section{First hits and the spatial threshold}\label{sec:spatial}

Take $m\ge2$ copies of $\Z^d$ in a free product. At each step choose a factor uniformly and, in it, a signed coordinate step with law $\kappa$. All $2d$ probabilities are positive. For a walk in one copy put
\[
 k_n=\kappa^{*n},\qquad K_t(x)=\sum_{n\ge0}t^n k_n(x),\qquad g(t)=K_t(0).
\]
Assume $g(1),g'(1)<\infty$, using left derivatives at one. For $0\le t\le1$ let $H_t(x)$, $x\ne0$, be the generating function of the first hitting time of $x$ from $0$, with the contribution of a missed hit set to zero. Cutting paths at their first hit gives $K_t(x)=g(t)H_t(x)$. In particular $H_1(x)=H(x)\le1$. The first positive return series is
\begin{equation}\label{eq:return}
 F(t)=1-\frac1{g(t)}=t\sum_s\kappa(s)H_t(-s).
\end{equation}
After stepping to $s$ the target relative to the new position is $-s$, which matters when the signs have different probabilities.

Define the time change and the spatial sums by
\begin{equation}\label{eq:clock}
 z(t)=\frac{mt}{1+(m-1)F(t)},\qquad
 S(q,t)=\sum_{x\ne0}H_t(x)^q,\qquad L(q,t)=(m-1)S(q,t).
\end{equation}
We will require $z'(t)>0$ on $[0,1]$, including at one. The next proposition separates this scalar condition from the one involving $q$.

\begin{proposition}[Spatial threshold]\label{prop:threshold}
Under these hypotheses,
\begin{equation}\label{eq:pressure}
 P(q)=-q\log z(t_q),\qquad
 t_q=\begin{cases}
  1 &\text{if }L(q,1)\le1,\\
  \text{the unique }t\in(0,1)\text{ with }L(q,t)=1 &\text{if }L(q,1)>1.
 \end{cases}
\end{equation}
The pressure is $C^1$ wherever $t_q<1$.
\end{proposition}

\begin{proof}
We give the first-hit decomposition including its boundary of convergence. Denote by $U=U(z)$ the series of first returns in the free product whose first step uses one specified factor, including the probability of that choice. Retain only steps that start and end in a chosen lattice. Steps along the same generators in another coset belong to the exterior excursion. By reduced normal form, a path leaving the lattice must return to its departure vertex before visiting another lattice vertex. Before each retained step one may insert any sequence of such excursions, split at their successive returns. Their total weight, including the empty sequence, is $E=1/(1-(m-1)U)$. The effective variable is $T=(z/m)E$. For a first hit there is no final sequence at the target (Figure~\ref{fig:slots}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,
  inside/.style={ink,very thick,->,shorten >=3pt,shorten <=3pt},
  outside/.style={aqua,thick,->,shorten >=2pt,shorten <=2pt}]
  \foreach \v/\lab in {0/e,3/a,6/a^2} {
    \fill[ink] (\v,0) circle (2.3pt) node[below=4pt] {$\lab$};
  }
  \draw[inside] (0,0)--node[below] {$z/m$}(3,0);
  \draw[inside] (3,0)--node[below] {$z/m$}(6,0);
  \foreach \x in {0,3} {
     \draw[outside] (\x,0) .. controls +(-1.4,1.72) and +(1.4,1.72) .. (\x,0);
     \node[aqua] at (\x,.83) {$E$};
  }
  \draw[rust,thick,dashed,->,shorten >=2pt,shorten <=2pt]
     (6,0) .. controls +(-1.4,1.72) and +(1.4,1.72) .. (6,0);
  \node[rust] at (6,.83) {$E$};
  \draw[black!27] (7.33,-.48)--(7.33,1.58);
  \node[anchor=west,ink] at (7.75,1.15) {First hit of $a^2$};
  \node[anchor=west] at (11.55,1.15) {$T^2$};
  \node[anchor=west,rust] at (7.75,.21) {Endpoint $a^2$};
  \node[anchor=west] at (11.55,.21) {$T^2 E$};
  \node[anchor=west] at (7.75,-.5) {$T=(z/m)E$};
\end{tikzpicture}
\caption{Two retained steps along one generator $a$. Each solid loop denotes a sequence of exterior excursions, with total weight $E$. The dashed slot is available only if the endpoint may have been visited before. Both weights on the right omit the common factor $\kappa(a)^2$.}\label{fig:slots}
\end{figure}

A first return starting in the specified factor begins with a step $s$ and continues to a first hit of $-s$ in relative coordinates. Thus as nonnegative formal series,
\begin{equation}\label{eq:formal}
 U=\frac zm\sum_s\kappa(s)H_T(-s),\qquad
 T=\frac{z/m}{1-(m-1)U}=\frac zm\big(1+(m-1)F(T)\big).
\end{equation}
At $z=z(t)$ iteration of the last equation from zero increases and is bounded by $t$. The outer factor $z$ makes the formal coefficients stabilize degree by degree. Monotone convergence therefore evaluates the series at the limit of the iteration. Continuity gives a fixed point in $[0,t]$, necessarily $t$ by strict increase of $z(\cdot)$. This proves $T(z(t))=t$ even at one. Now
\[
 mU=\frac{mF(t)}{1+(m-1)F(t)}<1,\qquad
 G_{z(t)}(e)=\frac1{1-mU}=mg(t)-m+1.
\]
The formula at $t=0$ follows directly.

A nonempty reduced word $x_1\cdots x_j$ consists of nonzero lattice vectors in successively different factors. By reduced normal form a path cannot visit a longer prefix before first hitting each shorter one. At the first hit of each prefix, translate on the left by its inverse to restart the walk at the identity. Multiplying these first-hit weights and allowing all loops at the destination gives
\[
 G_{z(t)}(x_1\cdots x_j)=(mg(t)-m+1)\prod_{i=1}^j H_t(x_i).
\]
Summing the $q$th powers over the $m(m-1)^{j-1}$ possible factor strings of length $j$ yields
\begin{equation}\label{eq:geometric}
 \sum_w G_{z(t)}(w)^q
 =(mg(t)-m+1)^q
 \left(1+m S(q,t)\sum_{j\ge0}L(q,t)^j\right).
\end{equation}
This is finite precisely for $L(q,t)<1$. At $t=1$ the series diverges if $L(q,1)=1$ and converges if $L(q,1)<1$.

It remains to exclude \emph{every} $z>z(1)$. If $mU\ge1$, then $G_z(e)=\infty$. Otherwise the first expression for $T$ in \eqref{eq:formal} and monotonicity of $U$ imply $T>1$. For a general path ending in the retained lattice there is one further slot for exterior excursions after the last retained step. Thus $G_z(x)=E K_T(x)$ on that lattice as nonnegative sums. For this multiplier in the symmetric two-factor setting see \cite[(7.3)--(7.5)]{DWY}. Since $k_n$ is supported on at most $(2n+1)^d$ sites,
\begin{equation}\label{eq:cap}
             \norm{T^n k_n}_q\ge T^n(2n+1)^{d(1/q-1)}\longrightarrow\infty.
\end{equation}
This rules out spatial summability even if $g$ has radius greater than one.

For fixed $q$, $L(q,t)$ starts at zero, increases strictly and tends to $L(q,1)$, possibly infinite, by monotone convergence. On $0\le t\le r<1$ we have $\sum_{x\ne0} H_r(x)\le(1-r)^{-1}$. On compact order intervals in $(1,\infty)$, the absolute $q$ and $t$ derivatives of $H_t(x)^q$ are bounded respectively by
\[
       C H_r(x),\qquad C\sum_{n\ge1}n r^{n-1} k_n(x),
\]
using boundedness of $s^{q-1}|\log s|$ on $(0,1]$ and domination of first-hit coefficients by endpoint probabilities. Both bounds are summable. This proves interior continuity and $C^1$ regularity. Now \eqref{eq:radius}, \eqref{eq:geometric} and \eqref{eq:cap} give \eqref{eq:pressure}. At interior roots $\partial_t L>0$, so the implicit function theorem applies.
\end{proof}

\subsection{Which derivative decides the corner?}

\begin{proposition}[Slope test]\label{prop:slope}
In Proposition~\ref{prop:threshold}, suppose $L(\alpha,1)=1$ and $S(\beta,1)<\infty$ for some $1<\beta<\alpha$. Put
\begin{equation}\label{eq:D}
 D=(m-1)\alpha\sum_{x\ne0} H_1(x)^{\alpha-1}H'_1(x)\in(0,\infty].
\end{equation}
Then $t_q=1$ exactly for $q\ge\alpha$. The only possible corner is at $\alpha$, and
\begin{equation}\label{eq:slope}
 \jump P'(\alpha)=\frac{\alpha z'(1)}{z(1)}
            \frac{-\partial_q L(\alpha,1)}{D},
\end{equation}
with value zero for $D=\infty$. The numerator is strictly positive. A sufficient condition for $D<\infty$ is $\sum_{n\ge1}n k_n\in\ell^\beta$.
\end{proposition}

\begin{proof}
Every $H_1(x)$ off zero is positive, and none equals one because infinitely many terms contribute to $L(\alpha,1)=1$. Hence $L(q,1)$ is strictly above one below $\alpha$ and strictly below one above it. For each fixed $r<1$, $L(\alpha,r)<1$ and the inequality persists for nearby orders. Thus $t_q\to1$ as $q\uparrow\alpha$.

Near $(\alpha,1)$ the summands of $\partial_q S$ are dominated in absolute value by $C H_1(x)^\beta$, so $\partial_q L$ is continuous from inside and $\partial_q L(\alpha,1)<0$. In the time variable each $H_t(x)$ has nonnegative coefficients. Its $\alpha$th power is increasing and convex, so its secants to the endpoint increase to the left derivative there. Summing by monotone convergence identifies the left derivative of $L(\alpha,t)$ at one with $D$, allowing infinity. No expansion of a nonintegral power into a series with positive coefficients is needed.

Set $t=t_q$ for $q<\alpha$. Since $L(q,t)=L(\alpha,1)$,
\[
 \frac{1-t}{\alpha-q}
 =\frac{(L(q,t)-L(\alpha,t))/(\alpha-q)}
        {(L(\alpha,1)-L(\alpha,t))/(1-t)}
 \ \longrightarrow\ \frac{-\partial_q L(\alpha,1)}{D}.
\]
The excess over the linear branch is $q\log(z(1)/z(t))$. Dividing by $\alpha-q$ gives \eqref{eq:slope}. Finally $H'_1\le\sum_{n\ge1}n k_n$ off zero. Since $H_1\in\ell^\beta$ there and $H_1^{\alpha-1}\le H_1^{\beta-1}$, H\"older's inequality proves the sufficient condition.
\end{proof}

\subsection{The square in the symmetric case}

When $\kappa$ is symmetric there is a useful test for $z'>0$. Mark a vertex of a return path, as in \cite[proof of Lemma~4.19, (4.13)]{CGM}. Symmetry and convolution give
$\sum_x K_t(x)^2=\sum_n(n+1)t^n k_n(0)=g(t)+t g'(t)$.
Consequently
\begin{equation}\label{eq:square}
 S(2,t)=\frac{g(t)+tg'(t)}{g(t)^2}-1=tF'(t)-F(t),\qquad
 z'(t)=\frac{m(1-L(2,t))}{(1+(m-1)F(t))^2}.
\end{equation}
In the notation $g(t)=\Phi_i(tg(t))$, $\Psi_i(s)=\Phi_i(s)-s\Phi'_i(s)$ of \cite[(2.7)--(2.9)]{CG}, differentiation gives $\Psi_i(tg(t))=1/(1+S(2,t))$. The lattice examples of \cite[\S6.1.2]{CG} already vary this squared threshold. Tuning $L(2,1)=1$ would give $z'(1)=0$. Instead, if $L(\alpha,1)=1$ at $\alpha<2$, strict decrease in the order gives $L(2,1)<1$ and hence $z'>0$ throughout $[0,1]$.

\section{Prescribing the order}\label{sec:tuning}

Fix $\alpha>1$ and $1<\beta<\alpha$. We take $m=2$. For $\lambda\in[0,\lambda_*]$ with $\lambda_*<1$, choose a coordinate with weights
\[
 w_j=\lambda\unit_{\{j=1\}}+\frac{1-\lambda}d .
\]
Independently take the negative sign with probability $\delta\in(0,1)$, so $\kappa(e_j)=(1-\delta)w_j$ and $\kappa(-e_j)=\delta w_j$. We first choose the sign bias and $\lambda_*$ independently of $d$, then choose $d$ and finally tune $\lambda$.

\subsection{Making two sites carry enough mass}

\emph{Symmetric prescription, $1<\alpha<2$.}
Set $\delta=1/2$. On the line, simple walk hits both $1$ and $2$ almost surely. Indeed the probability of reaching $j>0$ before $-N$ from zero is $N/(N+j)$, by stopping the walk on this finite interval. Choose $M$ so that the probability of hitting $2$ by time $M$ exceeds $2^{-1/\alpha}$. This also ensures a hit of $1$. Conditional on using only the first coordinate for $M$ steps the walk is exactly this line walk. At $\lambda_*$ the conditioning event has probability $w_1^M\ge\lambda_*^M$. Taking $\lambda_*$ sufficiently close to one gives $H_1(e_1),H_1(2e_1)>2^{-1/\alpha}$ in every dimension and hence $S(\alpha,1)>1$.

\emph{Unrestricted prescription, $\alpha>1$.}
Take $\delta>0$ small and $\lambda_*<1$ close enough to one that
\[
 a=2\sqrt{\delta}<1/3,\qquad p^{2\alpha}>1/2,\qquad p=(1-\delta)\lambda_*.
\]
The first one and two positive steps along the first axis give $S(\alpha,1)\ge p^\alpha+p^{2\alpha}>1$ at $\lambda_*$. A return needs equal numbers of signs. Thus $k_n(0)\le a^n$ for $n\ge1$ by counting sign strings, uniformly in $\lambda$ and $d$ (compare \cite[\S6.1.1]{CG}). The radius of $g$ is greater than one, precisely the situation where the spatial estimate \eqref{eq:cap} is useful. We also have
\[
 F'(t)=g'(t)/g(t)^2\le g'(1)\le a/(1-a)^2<1,\qquad
 z'(t)=\frac{2(1+F(t)-tF'(t))}{(1+F(t))^2}>0.
\]

\subsection{Spreading the mass with control of the derivative}

For either sign choice, denote normalized integration on the $d$-torus by $\langle\cdot\rangle$. The Fourier multiplier is
\[
 \phi(\theta)=\sum_{j=1}^d w_j\big((1-\delta)e^{i\theta_j}+\delta e^{-i\theta_j}\big).
\]
The squared modulus of the $j$th parenthesis is $1-4\delta(1-\delta)\sin^2\theta_j$. Using $\sqrt{1-s}\le1-s/2$ and the lower bound on all weights gives
\[
 |\phi(\theta)|^n\le
 \exp\left(-\frac{cn}{d}\sum_{j=1}^d\sin^2\theta_j\right),
 \qquad c=2\delta(1-\delta)(1-\lambda_*)>0.
\]
Choose an integer $B$ with $B(1-1/\beta)>4$. For $d\ge B$ the mean of the $d$ squared sines equals the average of the means on the $d$ cyclic windows of $B$ successive coordinates. Apply Jensen's inequality to the exponential, then integrate each window separately. The $B$ coordinates within a window are distinct, so
\begin{equation}\label{eq:window}
 \langle|\phi|^n\rangle
 \le \left(\int_{-\pi}^{\pi} e^{-(cn/B)\sin^2\theta}\frac{\dd\theta}{2\pi}\right)^B
 \le C_{B,c}(1+n)^{-B/2}.
\end{equation}
The last estimate follows by bounding $|\sin\theta|$ below by a constant times the distance to $\pi\Z$. By Fourier inversion and unit mass,
\[
 \norm{k_n}_\beta\le\norm{k_n}_\infty^{1-1/\beta}
 \le\langle|\phi|^n\rangle^{1-1/\beta}.
\]
Thus $\sum_{n\ge1} n\norm{k_n}_\beta$ has summable tails uniformly in $\lambda$ and $d\ge B$. In particular $g(1),g'(1)$ are finite and $K_1,\sum_{n\ge1}n k_n\in\ell^\beta$. For each fixed $d$, truncating at finite times proves continuity in $\lambda$ of $K_1$ in $\ell^\beta$, and hence of $H_1$ off zero since $g(1)\ge1$. The inclusion $\ell^\beta\subset\ell^\alpha$ gives continuity of $S(\alpha,1)$.

At $\lambda=0$, orthogonality gives
$\langle|\phi|^2\rangle=((1-\delta)^2+\delta^2)/d$.
Hence $\langle|\phi|^n\rangle\to0$ for each fixed $n\ge1$, by Cauchy--Schwarz for $n=1$ and $|\phi|\le1$ otherwise. Dominated convergence now gives
\[
 S(\alpha,1)^{1/\alpha}\le\sum_{n\ge1}\norm{k_n}_\beta\longrightarrow0
 \qquad(d\to\infty,\ \lambda=0).
\]
Fix a dimension making this quantity less than one. Continuity and the two-site bound supply an interior $\lambda$ with $S(\alpha,1)=1$. For the symmetric prescription \eqref{eq:square} gives $z'>0$ at this choice of law. For the biased prescription we already checked that inequality. Proposition~\ref{prop:slope} gives a strictly positive pressure jump because $D<\infty$. It also excludes any other corner. All inverse generators retain positive mass.

\subsection{From a single order to a finite set}

\begin{proof}[Completion of the proof of Theorem~\ref{th:finite}]
First add a holding probability by replacing $\mu$ with $\nu=\eta\delta_e+(1-\eta)\mu$, where $0<\eta<1$. Then
\begin{equation}\label{eq:lazy}
 e^{P_\nu(q)/q}=\eta+(1-\eta)e^{P_\mu(q)/q}.
\end{equation}
Indeed, summing the binomial expansion for the walk with holding gives, for $0\le z<1/\eta$,
\[
 G_z^\nu=(1-\eta z)^{-1}G^\mu_{(1-\eta)z/(1-\eta z)}.
\]
The new argument increases from zero to infinity, crossing the finite radius in \eqref{eq:radius} before $1/\eta$. This proves \eqref{eq:lazy}. The new pressure depends smoothly on $q$ and the old pressure, with strictly positive derivative in the old pressure. Thus it preserves the corner set.

Take the direct product of the groups for the selected orders and independent simultaneous steps according to their laws with holding. The support permits a move in any single coordinate and a simultaneous hold, so it generates the group as a semigroup and the walk is aperiodic. Symmetry is preserved if all the coordinate laws are symmetric. Endpoint laws are products and pressures add. At each prescribed order exactly one summand has a jump. A symmetric generating law with holding on a finite group has pressure zero by the uniform support bound, giving the empty set. Proposition~\ref{prop:symm} proves the symmetric restriction.
\end{proof}

\section{The uniform walk}\label{sec:uniform}

We prove Theorem~\ref{th:uniform}. Throughout this section $m=2$ and $\kappa$ is simple walk on $\Z^d$, $d\ge6$. We use the Euclidean norm $|x|$ and write $X_n$ for the lattice endpoint. Constants may depend on $d$.

\subsection{Regularity of the time change}

The multiplier is $\phi=d^{-1}\sum_j\cos\theta_j$. The only points on the torus where $|\phi|=1$ are the origin and the point with all coordinates $\pi$. Near each, $1-|\phi|$ is comparable to squared distance. Integrating $|\phi|^n$ and, for the even return, restricting the integral of $\phi^{2n}$ to a ball of radius $c/\sqrt n$ about zero, gives
\begin{equation}\label{eq:heat}
 \norm{k_n}_\infty\le C_d n^{-d/2},\qquad k_{2n}(0)\ge c_d n^{-d/2}\qquad(n\ge1).
\end{equation}
In particular $g(1),g'(1)$ are finite.

We need the strict inequality $S(2,1)<1$. For $d\ge6$, Jensen's inequality for the even power on cyclic windows of six cosines bounds $k_{2n}(0)$ by the corresponding return in dimension six. In that dimension $\phi$ and $-\phi$ have the same distribution. Since $1-\cos\theta\ge2\theta^2/\pi^2$ on $[-\pi,\pi]$, extending six Gaussian integrals to the line gives
\[
 k_{2n}(0)\le2\langle e^{-2n(1-\phi)}\rangle\le2(3\pi/(8n))^3.
\]
Thus the contribution of $n>16$ at times $2n$ to $g'(1)$ is at most $4(3\pi/8)^3/16<0.41$. Odd returns vanish. For the shorter walks let $a_{j,n}$ count closed words of length $2n$ in $j$ dimensions. Choosing the positions and signs of steps on the last axis gives
\[
 a_{0,n}=\unit_{\{n=0\}},\qquad
 a_{j,n}=\sum_{i=0}^n\binom{2n}{2i}\binom{2i}i a_{j-1,n-i}.
\]
Evaluation through $n=16$ gives
\[
 \sum_{n=1}^{16}\frac{2n\,a_{6,n}}{12^{2n}}
 =\frac{136041833987184946395107591515}{366321471913225009766898597888}<0.372 .
\]
Hence $g'(1)<1$ and \eqref{eq:square} gives $S(2,1)=F'(1)-F(1)\le g'(1)<1$. This proves $z'>0$ up to one.

\subsection{Locating the transition}

Write $r_0=d/(d-2)$. For $r>r_0$, \eqref{eq:heat} implies $\sum_n\norm{k_n}_r<\infty$ by the estimate $\norm{k_n}_r\le\norm{k_n}_\infty^{1-1/r}$. On the other hand $K_1\notin\ell^{r_0}$. Indeed $\E|X_n|^2=n$, so retaining $n\le R^2/2$ gives
\[
 \sum_{|x|\le R}K_1(x)\ge \sum_{n\le R^2/2}\Pr(|X_n|\le R)\ge c R^2 .
\]
Every $\ell^{r_0}$ function has absolute sum $o(R^2)$ in this ball. Outside a fixed finite set H\"older bounds the sum by $C R^{d(1-1/r_0)}=C R^2$ times the tail norm, which can be made arbitrarily small.

It follows that $S(r,1)\to\infty$ as $r\downarrow r_0$. Since $S(2,1)<1$, each $H_1(x)$ off zero lies strictly between zero and one. Thus $S(r,1)$ decreases strictly and continuously on $(r_0,\infty)$, using domination at a slightly smaller exponent. This proves existence and uniqueness of $\alpha_d$ and gives the margin $\beta\in(r_0,\alpha_d)$ needed in Proposition~\ref{prop:slope}. Proposition~\ref{prop:threshold} gives strict separation from $-q\log z(1)$ below $\alpha_d$ and equality thereafter. By \eqref{eq:linear}, $-\log z(1)=\log\rho$.

\subsection{Testing the slope, including equality}

Put $u=\alpha_d-1\in(0,1)$. We claim that
\begin{equation}\label{eq:mean}
 D<\infty\quad\Longleftrightarrow\quad
                   \sum_{n\ge1}n\,\E[K_1(X_n)^u]<\infty.
\end{equation}
By nonnegativity the series equals $\sum_x K_1(x)^u K'_1(x)$. Its origin term is finite. Off zero differentiate $K_t=g(t)H_t$ at one. The contribution involving $g'(1)$ is $g(1)^u g'(1)S(\alpha_d,1)$, and the remaining sum is $g(1)^{u+1}D/\alpha_d$. This proves \eqref{eq:mean}.

If $(d-2)u>4$, take $r>r_0$ so close to $r_0$ that $du/(2r)>2$. H\"older and \eqref{eq:heat} yield
\[
 \E[K_1(X_n)^u]\le\norm{K_1}_r^u\norm{k_n}_{r/(r-u)}
 \le C n^{-du/(2r)}.
\]
For a lower bound put $M_n=\sum_{j=n}^{2n} k_j$. Pointwise $M_n\le C n^{1-d/2}$. Symmetry and the lower bound on even returns show that
\[
 \E[M_n(X_n)]=\sum_{j=n}^{2n} k_{n+j}(0)\ge c n^{1-d/2}.
\]
Since $K_1^u\ge M_n^u\ge(C n^{1-d/2})^{u-1}M_n$, we obtain
$\E[K_1(X_n)^u]\ge c' n^{-(d-2)u/2}$.
Thus the series in \eqref{eq:mean} diverges when $(d-2)u\le4$, including the harmonic case of equality. Proposition~\ref{prop:slope} gives exactly \eqref{eq:test}. In dimension six $u<1$ forces matching slopes despite $g'(1)<\infty$ and $z'(1)>0$.

\subsection{A finite lower bound for large dimensions}

For $d\ge23$ set $b=(d+2)/(d-2)$. We need $\alpha_d>b$, equivalently $S(b,1)>1$. Choose $k$ distinct coordinates and a sign on each. The $k!$ permutations of those steps all give a first hit at time $k$ of the same endpoint. Different signed sets have different endpoints, also across different $k$. In particular
\begin{equation}\label{eq:certificate}
 S(b,1)\ge\sum_{k=1}^{6} A_k(d),\qquad
 A_k(d)=\binom dk 2^k\left(\frac{k!}{(2d)^k}\right)^b
 =\prod_{i=0}^{k-1}(1-i/d)\left(\frac{k!}{(2d)^k}\right)^{4/(d-2)} .
\end{equation}
The product over $i$ is nondecreasing in $d$. The logarithmic derivative of the last power has the sign of $k\log(2d)-\log(k!)-k(1-2/d)>0$ for $k\le6$, $d\ge23$, since $k!\le k^k$ and $\log(46/6)>1$.

At $d=23$, let $(c_1,\ldots,c_6)=(482,253,137,75,40,21)$. The bounds $A_k(23)>c_k/1000$ can be checked using only the six integer inequalities
\[
 \left(1000\binom{23}k 2^k\right)^{21}(k!)^{25}>c_k^{21}\,46^{25k}
 \qquad (1\le k\le6).
\]
The lower bounds sum to $1.008$ (Figure~\ref{fig:threshold}). Thus $\alpha_d>b$ for every $d\ge23$, completing the proof of Theorem~\ref{th:uniform}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\begin{scope}[x=1.1cm,y=4.5cm]
 \fill[aqua!12] (3.5,.92) rectangle (6.5,1.056);
 \foreach \v/\lab in {0/0,.5/{0.5},1/1} {
   \draw[black!22] (.5,\v)--(6.5,\v);
   \node[anchor=east] at (.48,\v){$\lab$};
 }
 \draw[rust,dashed,thick] (.5,1)--(6.5,1);
 \foreach \i/\h in {1/.482,2/.735,3/.872,4/.947,5/.987,6/1.008} {
   \draw[ink,line width=1.6pt] (\i,0)--(\i,\h);
   \fill[ink] (\i,\h) circle (2.2pt);
   \node[below] at (\i,0){$\i$};
 }
 \node[anchor=west,ink,inner sep=1pt] at (3.10,.872) {$0.872$};
 \foreach \i/\h/\lab in {1/.482/0.482,2/.735/0.735}
    \node[anchor=south,ink,inner sep=1.6pt,fill=white] at (\i,{\h+.025}) {$\lab$};
 \node[anchor=north] at (3.5,-.102){Number of terms};
\end{scope}
\draw[black!23] (7.75,-.45)--(7.75,4.75);
\begin{scope}[xshift=9cm,x=1.65cm,y=.45cm]
 \foreach \v/\lab in {0/0.92,4/0.96,8/1} {
   \draw[black!22] (.5,\v)--(3.5,\v);
   \node[anchor=east] at (.48,\v){$\lab$};
 }
 \draw[rust,dashed,thick] (.5,8)--(3.5,8);
 \foreach \i/\h/\lab/\j in {1/2.7/0.947/4,2/6.7/0.987/5,3/8.8/1.008/6} {
   \draw[aqua,line width=1.6pt] (\i,0)--(\i,\h);
   \fill[aqua] (\i,\h) circle (2.2pt);
   \node[below] at (\i,0){$\j$};
   \ifnum\i=1
      \node[anchor=west,aqua,inner sep=1pt] at (1.08,2.7) {$\lab$};
   \else
      \node[anchor=south,aqua,inner sep=1pt] at (\i,{\h+.223}) {$\lab$};
   \fi
 }
 \node[anchor=north] at (2,-1.02){Last three terms, enlarged};
\end{scope}
\end{tikzpicture}
\caption{Cumulative rational lower bounds $\sum_{k=1}^j c_k/1000$ for the first $j$ contributions in \eqref{eq:certificate}, at $d=23$ and $b=25/21$. The dashed line marks one. The right panel expands the scale near the threshold. The first five bounds leave a gap of $0.013$, which the sixth more than fills.}\label{fig:threshold}
\end{figure}

\clearpage
\section{A comparison without semigroup generation}\label{sec:runs}

Without inverse steps a single letter can separate the runs of lattice steps permanently. The resulting law generates a proper subsemigroup. In $\Z^k*\Z$, with $k\ge2$, take only the $k$ positive coordinate generators, each with probability $r/k$, and the positive generator $c$ of the second factor with probability $ur$, where $r=1/(1+u)$ and $u>0$. Write $B_n(q)$ for the sum of the $q$th powers of the multinomial probabilities for $n$ uniform choices among the $k$ axes, and set
\[
             B(q,t)=\sum_{n\ge0}B_n(q)t^n,\qquad B_0(q)=1.
\]
The number of outcomes is $O_k((n+1)^{k-1})$. If two counts differ by at least two, moving a unit from the larger to the smaller increases the multinomial probability. Thus at a largest atom all counts differ by at most one. Stirling's formula bounds that atom by $C_k(n+1)^{-(k-1)/2}$. Therefore
\[
 c_{k,q}(n+1)^{-(k-1)(q-1)}
 \le B_n(q)\le C_{k,q}(n+1)^{-(k-1)(q-1)/2}.
\]
In particular $B(q,\cdot)$ has radius one.

Free-product normal form recovers the coordinate counts in each run before, between and after the letters $c$. Consecutive separators retain their multiplicity, so even empty runs are recovered. After removal of the common factor $r^{nq}$, a run of length $j$ contributes $B_j(q)t^j$ and a separator contributes $u^qt$. Summing over the number of separators yields the formal identity
\[
 \sum_{n\ge0} r^{-nq}t^n\sum_x p_n(x)^q
       =\frac{B(q,t)}{1-u^q t B(q,t)} .
\]
Fix $\alpha>1$, choose $(k-1)(\alpha-1)>4$, and set $u=B(\alpha,1)^{-1/\alpha}\in(0,1)$. The weights $u^\alpha B_n(\alpha)$ at gaps $n+1$ now form a probability law of finite mean. Indeed the upper bound above has decay exponent greater than two. For a related renewal formulation in the infinite-mean regime see Sohier \cite[\S1.1, (1.1)]{Sohier}.

Let $J(q,t)=u^qtB(q,t)$. Since $u<1$ and $B_n(q)$ is nonincreasing in $q$, we have $J(q,1)>1$ below $\alpha$, $J(\alpha,1)=1$, and $J(q,1)<1$ above $\alpha$. Nonnegativity of the geometric expansion gives radius $\tau(q)=1$ for $q\ge\alpha$ and the unique root $J(q,\tau(q))=1$ in $(0,1)$ otherwise. Thus $P(q)=q\log r-\log\tau(q)$. Near $(\alpha,1)$ both first partial derivatives of $J$ extend continuously from $t<1$, by the strict exponent margin and $-s^q\log s\le C_\varepsilon s^{q-\varepsilon}$ on $(0,1]$. We have $\partial_q J<0$ and $\partial_t J>0$ there. Here the excess over the linear branch is $-\log\tau(q)$ with coefficient one. The secant calculation of Proposition~\ref{prop:slope} therefore gives $\jump P'(\alpha)=-\partial_q J(\alpha,1)/\partial_t J(\alpha,1)>0$. Interior roots are regular by the implicit function theorem, since the factor $t^n$ permits termwise differentiation on compact interior intervals.

For instance, take $k=2$ and $\alpha=6$. Write $a,b$ for the two positive coordinate generators. Within each run they commute, so the element $a^n b^n$ of length $2n$ admits $n+1$ splits into two elements of length $n$, namely $(a^j b^{n-j})(a^{n-j} b^j)$ for $0\le j\le n$. Yet the run boundaries are recovered exactly. With inverse steps available, separators can disappear. The excursions in Section~\ref{sec:spatial} account for precisely these cancellations.

\section*{Contributions}
Mark Gladden directed the research at EQP AI, selected the problems and oversaw the work. AI systems contributed substantially to mathematical derivations, literature analysis, criticism of the arguments, figures and manuscript preparation. The results are presented with written proofs.

\clearpage
\begingroup
\raggedright
\bibliographystyle{unsrtnat}
\bibliography{paper}
\endgroup
\end{document}